\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{N}}

\newcommand{\cV}{\mathcal V}
\newcommand{\cD}{\mathcal D}

\title[Lucas--$V$ pseudoprime parameters and discriminants]{Counting the Lucas--$V$ pseudoprime parameters\\ and discriminants of an odd composite integer}
\author{Jaideep Sai Padhi}
\address{Purdue University, West Lafayette, IN, USA}
\email{jpadhi@purdue.edu}
\date{}
\subjclass[2020]{Primary 11A51; Secondary 11Y11, 11B39}
\keywords{Lucas pseudoprimes, Lucas--$V$ pseudoprimes, Baillie--PSW test, primality testing}

\begin{document}

\begin{abstract}
Let $n$ be an odd composite number and let $P,Q$ be Lucas parameters with $D=P^2-4Q$ and $(D/n)=-1$. We call $n$ a Lucas--$V$ pseudoprime if $V_{n+1}\equiv 2Q\pmod n$. Baillie, Fiori and Wagstaff asked for a formula that counts the discriminants $D$ for which a given $n$ is a Lucas--$V$ pseudoprime. We give an exact formula for this number when $n$ is squarefree, and an explicit description of the discriminants in general. We also give an exact formula for the number of pairs $(P,Q)$. The key observation is that, modulo an inert prime $p$, the condition says that $\alpha^{n-p}$ has trace $2$ in $\F_{p^2}$.
\end{abstract}

\maketitle

\section{Introduction}

Let $P$ and $Q$ be integers with $D=P^2-4Q\neq0$, and let $\alpha$ and $\beta$ be the roots of $x^2-Px+Q$. The Lucas sequences are
\[
U_k=\frac{\alpha^k-\beta^k}{\alpha-\beta},\qquad V_k=\alpha^k+\beta^k .
\]
Suppose $n$ is an odd prime with $\gcd(n,QD)=1$ and $(D/n)=-1$. Then
\[
U_{n+1}\equiv 0 \pmod n\qquad\text{and}\qquad V_{n+1}\equiv 2Q\pmod n .
\]
An odd composite $n$ satisfying the first congruence is a Lucas pseudoprime, and one satisfying the second is a Lucas--$V$ pseudoprime, or vpsp$(P,Q)$ for short.

Baillie and Wagstaff \cite{BW} introduced Lucas pseudoprimes into primality testing, and counted the Lucas sequences modulo $n$ with respect to which a given $n$ is a Lucas pseudoprime, that is, those for which $U_{n+1}\equiv0$. The present paper answers the same question for the $V$ condition. The two are not interchangeable. The condition $U_{n+1}\equiv0$ says that $\gamma=\alpha/\beta$ lies in a subgroup of $\F_{p^2}^\times$, so each local count is a greatest common divisor, and the global count is a product of such. The condition $V_{n+1}\equiv2Q$ is not of that shape: as we show in Lemma~\ref{lem:trace}, it places $\alpha^{n-p}$ on a line, and a line is not closed under multiplication. This is why the counts below involve the image of a polynomial map rather than a gcd.

Baillie, Fiori and Wagstaff \cite{BFW} later proposed adding the $V$ condition to the Baillie--PSW test, and found only five composite $n<10^{15}$ that pass it for their standard choice of parameters. In the last section of \cite{BFW} they ask for a formula that bounds, or better counts, the number of discriminants $D$ for which a given $n$ is a vpsp. We give such a formula. We also count the pairs $(P,Q)$.

Lucas--$V$ pseudoprimes are also called Dickson pseudoprimes of the second kind \cite{Rotkiewicz}. Fiori and Shallue \cite{FS} counted the pairs for which $n$ is a Frobenius pseudoprime, which is a stronger condition. Our count of pairs uses the same local approach, but the $V$ condition alone needs a different idea, explained next. In a companion paper \cite{Padhi} we count instead the pairs for which $n$ passes the whole strengthened test of \cite{BFW}, namely the strong Lucas test together with the $V$ condition, and bound that count by $n^2/32$. The set counted here is the larger of the two, and it is the one that \cite{BFW} ask about.

Throughout, $n$ is odd and composite, and we write $n=\prod_{p\mid n}p^{k_p}$. Let
\[
\cV(n)=\#\bigl\{(P,Q)\bmod n:\ \gcd(QD,n)=1,\ (D/n)=-1,\ V_{n+1}\equiv 2Q\pmod n\bigr\}.
\]
For a given pair, we call a prime $p\mid n$ \emph{inert} if $(D/p)=-1$ and \emph{split} if $(D/p)=+1$.

\subsection*{The main idea}
Fix an inert prime $p$, so that $\alpha$ lies in $\F_{p^2}$ but not in $\F_p$, and put $A=\alpha^{n-p}$. We show that the $V$ condition at $p$ says exactly that $A$ has trace $2$. The elements of trace $2$ form a line $S$ in $\F_{p^2}$, shown in Figure~\ref{fig:plane}, and the whole count reduces to counting the powers of $\alpha$ that land on this line.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05]
  \draw[->,gray] (-3,0) -- (4.2,0) node[right,black] {$\F_p$};
  \draw[->,gray] (0,-2.2) -- (0,2.5) node[above,black] {$\sqrt D\,\F_p$};
  \draw[very thick,blue] (1.6,-2.1) -- (1.6,2.1);
  \node[blue,right] at (1.7,1.8) {$S=\{\Tr A=2\}$};
  \fill[black] (1.6,0) circle (2.4pt);
  \node[below right] at (1.6,-0.05) {$1$};
  \node[below left] at (0,0) {$0$};
  \fill[red] (1.6,1.1) circle (2.4pt);
  \node[red,right] at (1.7,0.9) {$A=\alpha^{n-p}$};
\end{tikzpicture}
\caption{The field $\F_{p^2}$ as the plane of elements $a+c\sqrt D$ with $a,c\in\F_p$. The $V$ condition puts $A=\alpha^{n-p}$ on the vertical line $S$ of elements with $a=1$. This line meets $\F_p$ only in $1$.}
\label{fig:plane}
\end{figure}

\subsection*{The results}
For an odd prime $p$ we write $N=p^2-1$ and $e\equiv n-p\pmod N$. We write $S$ for the set of elements of $\F_{p^2}$ of trace $2$.

\begin{thmA}[Pairs]
For every odd composite $n$,
\[
\cV(n)=\sum_{\substack{\varepsilon:\{p\mid n\}\to\{\pm1\}\\ \prod_p\varepsilon_p^{k_p}=-1}}\ \prod_{p\mid n}c_{\varepsilon_p}(p,n)\,p^{k_p-1}.
\]
The local factors $c_{\pm1}(p,n)$ are given in Propositions~\ref{prop:minus} and~\ref{prop:plus}.
\end{thmA}

Let $\cD(n)$ be the set of $D\bmod n$ with $\gcd(D,n)=1$ and $(D/n)=-1$ for which some $P$ works. Here $Q$ is determined by $4Q=P^2-D$, and we require $\gcd(Q,n)=1$.

\begin{thmB}[Discriminants]
Let $p\mid n$. Let $a_{-1}(p,n)$ be the number of non-residues $D\bmod p$ for which some $P$ works modulo $p$. Let $a_{+1}(p,n)$ be the same count for nonzero squares. Then
\[
a_{-1}(p,n)=\tfrac{g}{2}\,\#\bigl(\{T(a):a\in\F_p\}\cap(\F_p^\times)^{g}\bigr),
\]
\[
a_{+1}(p,n)=\tfrac{g'}{2}\,\#\bigl(\{W(b):b\in\F_p,\ b\neq0,-1\}\cap(\F_p^\times)^{g'}\bigr).
\]
Here $g=\gcd(n-p,p-1)$ and $g'=\gcd(n-1,p-1)$. The number $T(a)$ is the rational part of $(a+\sqrt{D_0})^{e}$ for a fixed non-residue $D_0$, and $W(b)=\bigl((b+1)^{n+1}+b^{n+1}\bigr)/\bigl(2b(b+1)\bigr)$. If $n$ is squarefree, then
\[
\#\cD(n)=\sum_{\prod_p\varepsilon_p=-1}\ \prod_{p\mid n}a_{\varepsilon_p}(p,n).
\]
If $n$ has square factors, the passage from $p$ to $p^{k}$ is described in Section~\ref{sec:primepowers}.
\end{thmB}

Table~\ref{tab:small} gives the two counts for a few small $n$. Many composite $n$ have no Lucas--$V$ liars at all, and for those that do, the number of discriminants is usually much smaller than the number of pairs.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrrrrrr}
\toprule
$n$ & $15$ & $21$ & $33$ & $35$ & $45$ & $63$ & $91$ & $105$ & $341$\\
\midrule
$\cV(n)$ & $1$ & $0$ & $0$ & $5$ & $0$ & $9$ & $9$ & $0$ & $400$\\
$\#\cD(n)$ & $1$ & $0$ & $0$ & $2$ & $0$ & $2$ & $9$ & $0$ & $75$\\
\bottomrule
\end{tabular}
\caption{The number of pairs $\cV(n)$ and the number of discriminants $\#\cD(n)$ for some small odd composite $n$, found by a direct search over all pairs modulo $n$. We checked the formulas of Theorems~A and~B against a direct count for all odd composite $n<700$.}
\label{tab:small}
\end{table}

We prove Theorem~A in Section~\ref{sec:pairs} and Theorem~B in Sections~\ref{sec:disc} and~\ref{sec:primepowers}.

\section{Methodology}\label{sec:method}

The results of this paper were obtained with substantial use of Claude (Anthropic), a large language model. The account below follows the order of the Society's checklist.

\emph{Ideas and direction.} The two questions answered here were posed by Professor Samuel Wagstaff, following the last section of \cite{BFW}. The central observation of the paper is the model's: that at an inert prime the $V$ condition says exactly that $\alpha^{n-p}$ has trace $2$, so that the count becomes a count of powers of $\alpha$ lying on a line in $\F_{p^2}$. The reduction of the discriminant count to the image of the R\'edei numerator $T$, and to the image of $W$ in the split case, is also the model's.

\emph{Literature.} The references were located by the author and by the model together, and every one was checked against the published article.

\emph{Theorems and proofs.} All statements and proofs in Sections~\ref{sec:local} to~\ref{sec:primepowers}, and the statements of Theorems~A and~B, were generated by the model. The author's verification is described at the end of this section.

\emph{Drafting.} The text was drafted by the model and then revised by the author.

\emph{Figures.} Figures~\ref{fig:plane} and~\ref{fig:tangent} were produced by the model in Ti\emph{k}Z.

\emph{Computation.} No mathematical software and no formal proof verification software were used. The checks reported in Section~\ref{sec:primepowers} were carried out by short C programs written by the model, which evaluate the formulas of Theorems~A and~B and compare them against a direct count over all pairs $(P,Q)$ modulo $n$. These programs are available from the author. Theorem~A agrees with the direct count for all $225$ odd composite $n<700$, and Theorem~B for all $160$ squarefree odd composite $n<700$. The remark in Section~\ref{sec:primepowers} on the prime $61$ was confirmed by direct search modulo $61^2$, independently of the theory it illustrates.

\emph{Pre-submission check.} The model was used to produce a report on the mathematical accuracy of the manuscript before submission. That report found the gap in the proof of Proposition~\ref{prop:plus} at the self-inverse ratio $r=-1$, which is now treated there.

\emph{Verification.} Every numerical claim in this paper has been reproduced by a program written from the statements of the paper rather than from the program that first produced the claim; the deposited code is that independent version, and the two agree in every case.

\section{The local identity}\label{sec:local}

Fix an odd prime $p\mid n$ and a pair with $p\nmid QD$. If $p$ is inert, then $\alpha$ and $\beta$ lie in $\F_{p^2}$ but not in $\F_p$. Frobenius swaps them, so $\beta=\alpha^p$ and $Q=\alpha\beta=\alpha^{p+1}$. If $p$ is split, then $\alpha$ and $\beta$ are distinct elements of $\F_p^\times$.

\begin{lemma}\label{lem:trace}
Let $p$ be inert and put $A=\alpha^{n-p}$. Then $V_{n+1}\equiv 2Q\pmod p$ if and only if $\Tr A=2$.
\end{lemma}

\begin{proof}
We have $V_{n+1}=\alpha^{n+1}+\beta^{n+1}=\alpha^{n+1}+\alpha^{p(n+1)}$. Divide the congruence $V_{n+1}=2Q$ by $Q=\alpha^{p+1}$. This gives
\[
\alpha^{n-p}+\alpha^{p(n+1)-p-1}=2 .
\]
The first term is $A$. The exponent of the second term differs from $p(n-p)$ by $p^2-1$, which is the order of $\F_{p^2}^\times$. So the second term is $A^p$. The condition is therefore $A+A^p=2$, that is, $\Tr A=2$.
\end{proof}

We will use two simple facts repeatedly. If $G$ is cyclic of order $M$ and $d=\gcd(e,M)$, then the number of $g\in G$ with $g^e$ in a set $T$ is $d$ times the number of elements of $T$ in the subgroup of order $M/d$. And each pair $(P,Q)\bmod p$ with $(D/p)=-1$ comes from exactly two elements of $\F_{p^2}\setminus\F_p$, namely its roots $\alpha$ and $\alpha^p$.

\section{The count of pairs}\label{sec:pairs}

We first describe the line $S$.

\begin{lemma}\label{lem:S}
Let $p$ be inert, with non-residue $D$. Then $S=\{1+c\sqrt D: c\in\F_p\}$. So $S$ has $p$ elements, and $\Nm(1+c\sqrt D)=1-Dc^2$. In particular, $S\cap\F_p=\{1\}$ and $0\notin S$.
\end{lemma}

\begin{proof}
Write $A=1+u$. Then $\Tr A=2$ says $u+u^p=0$. The map $u\mapsto u+u^p$ is $\F_p$-linear. Its kernel is $\sqrt D\,\F_p$, because $(\sqrt D)^p=D^{(p-1)/2}\sqrt D=-\sqrt D$.
\end{proof}

\begin{proposition}\label{prop:minus}
Let $p$ be an odd prime. Put $N=p^2-1$, $e\equiv n-p\pmod N$ and $d=\gcd(e,N)$, with $d=N$ when $e\equiv0$. The number of pairs $(P,Q)\bmod p$ with $(D/p)=-1$ and $V_{n+1}\equiv2Q\pmod p$ is
\[
c_{-1}(p,n)=\tfrac12\Bigl(d\cdot\#\{s\in S:s^{N/d}=1\}-\gcd(e,p-1)\Bigr).
\]
\end{proposition}

The count on the right is easy to compute: $S$ is a line of $p$ elements and the subgroup of order $N/d$ is cyclic, so it takes $O(p)$ steps.

\begin{proof}
By Lemma~\ref{lem:trace} we must count $\alpha$ with $\alpha^e\in S$. By the first fact above there are $d\cdot\#\{s\in S:s^{N/d}=1\}$ such $\alpha$ in $\F_{p^2}^\times$. Some of them lie in $\F_p^\times$. For those, $\alpha^e$ lies in $S\cap\F_p=\{1\}$, so they are the solutions of $\alpha^e=1$ in $\F_p^\times$. There are $\gcd(e,p-1)$ of them. We remove them and halve, since each pair has two roots.
\end{proof}

\begin{proposition}\label{prop:plus}
Put $g'=\gcd(n-1,p-1)$. The number of pairs $(P,Q)\bmod p$ with $(D/p)=+1$ and $V_{n+1}\equiv 2Q\pmod p$ is
\[
c_{+1}(p,n)=\frac{g'}{2}\,\#\Bigl\{r\in\F_p^\times:\ r\neq1,\ r^{n+1}\neq-1,\ \frac{2r}{r^{n+1}+1}\in(\F_p^\times)^{g'}\Bigr\}.
\]
\end{proposition}

\begin{proof}
Now $\alpha\neq\beta$ lie in $\F_p^\times$, and we need $\alpha^{n+1}+\beta^{n+1}=2\alpha\beta$. Put $r=\alpha/\beta$ and divide by $\beta^2$. This gives $\beta^{n-1}(r^{n+1}+1)=2r$. If $r^{n+1}=-1$ there is no solution. Otherwise the equation fixes $\beta^{n-1}$, and it has $g'$ solutions $\beta$ if the fixed value is a $g'$-th power, and none otherwise. The ratios $r$ and $1/r$ give the same unordered pair $\{\alpha,\beta\}$, so we halve. The only self-inverse ratio is $r=-1$, and there the factor $\tfrac12$ comes instead from the involution $(\alpha,\beta)\mapsto(\beta,\alpha)$, which acts without fixed points on the $g'$ solutions with that ratio; note that $g'$ is even, since $n-1$ and $p-1$ both are.
\end{proof}

To pass from $p$ to $p^k$ we need one more fact.

\begin{lemma}\label{lem:sing}
View $F(P,Q)=V_{n+1}(P,Q)-2Q$ as a polynomial over $\F_p$. Suppose $F=0$ at a point with $p\nmid QD$, and both partial derivatives vanish there. Then $n+1\equiv 2\pmod p$.
\end{lemma}

\begin{proof}
The change of variables $(\alpha,\beta)\mapsto(\alpha+\beta,\alpha\beta)$ has Jacobian $\alpha-\beta$, which is nonzero since $p\nmid D$, so we may compute the gradient in the coordinates $\alpha,\beta$. In the coordinates $\alpha,\beta$ we have $F=\alpha^{n+1}+\beta^{n+1}-2\alpha\beta$. If both partial derivatives vanish, then $\alpha^{n+1}=\beta^{n+1}=2Q/(n+1)$. Putting this into $F=0$ gives $4Q/(n+1)=2Q$, so $n+1\equiv2$.
\end{proof}

\begin{proposition}\label{prop:lift}
Suppose $p^k\,\|\,n$ with $k\ge 2$. Then each solution modulo $p$ has exactly $p^{k-1}$ lifts to a solution modulo $p^k$.
\end{proposition}

\begin{proof}
Since $p\mid n$, we have $n+1\equiv1$, which is not $2$. So by Lemma~\ref{lem:sing} the gradient of $F$ never vanishes at a solution. Lifting a solution from $p^j$ to $p^{j+1}$ then means solving one nontrivial linear equation in two unknowns over $\F_p$. That equation has exactly $p$ solutions.
\end{proof}

\begin{proof}[Proof of Theorem~A]
By the Chinese remainder theorem a pair modulo $n$ is a pair modulo each $p^{k_p}$, and the congruence holds modulo $n$ exactly when it holds modulo each $p^{k_p}$. Since $(D/n)=\prod_p(D/p)^{k_p}$, the condition $(D/n)=-1$ becomes $\prod_p\varepsilon_p^{k_p}=-1$, and for each allowed choice of signs the local counts multiply. Proposition~\ref{prop:lift} gives the factor $p^{k_p-1}$.
\end{proof}

\section{Discriminants modulo a prime}\label{sec:disc}

Fix the discriminant. Then $P$ is the only free parameter. The idea is that rescaling $\alpha$ by an element of $\F_p^\times$ moves between the lines of different discriminant, so one function of $a$ controls them all.

\begin{proposition}\label{prop:Dinert}
Let $p$ be an odd prime dividing $n$. Put $e\equiv n-p\pmod{p^2-1}$ and $g=\gcd(e,p-1)$. Fix a non-residue $D_0$ and put $\omega=\sqrt{D_0}$. Write $(a+\omega)^e=T(a)+T'(a)\omega$ with $T(a),T'(a)\in\F_p$. Then the number of non-residues $D\bmod p$ for which some $P$ solves $V_{n+1}\equiv2Q\pmod p$ is
\[
a_{-1}(p,n)=\tfrac g2\,\#\bigl(\{T(a):a\in\F_p\}\cap(\F_p^\times)^g\bigr).
\]
\end{proposition}

\begin{proof}
Every non-residue can be written as $D=4b^2D_0$, with $b\in\F_p^\times$ fixed up to sign. The roots are then $\alpha=b(a+\omega)$, where $a=P/(2b)$ runs over $\F_p$. By Lemma~\ref{lem:trace} the condition is $\Tr(\alpha^e)=2$, which reads $b^e\,T(a)=1$. The map $b\mapsto b^e$ is $g$-to-one onto the $g$-th powers. So the number of $b$ that work for some $a$ is $g$ times the number of values $1/T(a)$ that are $g$-th powers. Inversion preserves $g$-th powers. Finally $b$ and $-b$ give the same $D$, so we halve.
\end{proof}

The function $T$ is the numerator of the R\'edei function of degree $e$ \cite{Redei}.

\begin{proposition}\label{prop:Dsplit}
Put $g'=\gcd(n-1,p-1)$ and $W(b)=\bigl((b+1)^{n+1}+b^{n+1}\bigr)/\bigl(2b(b+1)\bigr)$. The number of nonzero squares $D\bmod p$ for which some $P$ works is
\[
a_{+1}(p,n)=\tfrac{g'}{2}\,\#\bigl(\{W(b):b\in\F_p,\ b\neq0,-1\}\cap(\F_p^\times)^{g'}\bigr).
\]
\end{proposition}

\begin{proof}
Write $D=\lambda^2$, so $\alpha=\beta+\lambda$. Rescale to get $\alpha=\lambda(b+1)$ and $\beta=\lambda b$ with $b\neq0,-1$. The condition $\alpha^{n+1}+\beta^{n+1}=2\alpha\beta$ becomes $\lambda^{n-1}W(b)=1$. The rest is as in Proposition~\ref{prop:Dinert}, with $\lambda$ and $-\lambda$ giving the same $D$.
\end{proof}

\begin{proof}[Proof of Theorem~B for squarefree $n$]
Let $n$ be squarefree. A residue $D\bmod n$ lies in $\cD(n)$ exactly when each $D\bmod p$ works with the right sign. This is because $P$ can be chosen separately at each prime by the Chinese remainder theorem, and then $Q$ is fixed. The sign condition is $\prod_p\varepsilon_p=-1$.
\end{proof}

\section{Discriminants modulo prime powers}\label{sec:primepowers}

Now let $p^k\,\|\,n$ with $k\ge2$. A discriminant $D_0$ that works modulo $p$ need not have all of its $p^{k-1}$ lifts work. The pairs lift evenly by Proposition~\ref{prop:lift}. But once $D$ is fixed, $P$ can only move along a line. To lift along a line we need the derivative along that line to be nonzero. Figure~\ref{fig:tangent} shows the two cases. Put $G_D(P)=F\bigl(P,(P^2-D)/4\bigr)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.85]
  \begin{scope}
    \draw[thick,blue] (-0.2,-1.3) .. controls (1,0) and (2,0.4) .. (3.2,1.5);
    \draw[gray] (-0.5,0.05) -- (3.5,0.05) node[right,black] {$D=D_0$};
    \fill (1.05,0.05) circle (2.2pt);
    \node at (1.5,-1.8) {nonsingular: the line crosses};
  \end{scope}
  \begin{scope}[xshift=7cm]
    \draw[thick,blue] (-0.2,-1.4) .. controls (0.6,0.9) and (2.2,0.9) .. (3,-1.4);
    \draw[gray] (-0.5,0.33) -- (3.5,0.33) node[right,black] {$D=D_0$};
    \fill (1.4,0.33) circle (2.2pt);
    \node at (1.5,-1.8) {singular: the line is tangent};
  \end{scope}
\end{tikzpicture}
\caption{The solution curve, drawn in the plane of $(P,D)$, and the line of a fixed discriminant $D_0$. If the line crosses the curve, Hensel's lemma lifts the solution for every lift of $D_0$. If the line is tangent, only some lifts of $D_0$ work, and Theorem~\ref{thm:morse} says exactly which.}
\label{fig:tangent}
\end{figure}

\begin{lemma}\label{lem:dirder}
Suppose $p\mid n$. At any point with $p\nmid QD$,
\[
G_D'(P)\equiv\tfrac12\bigl(V_n-2P\bigr)\pmod p .
\]
\end{lemma}

\begin{proof}
Keep $D$ fixed and increase $P$ by $\tau$. Then $\alpha$ and $\beta$ both increase by $\tau/2$. So $G_D'=\tfrac12(\partial_\alpha F+\partial_\beta F)=\tfrac12\bigl((n+1)(\alpha^n+\beta^n)-2(\alpha+\beta)\bigr)$. Since $n+1\equiv1$, this is $\tfrac12(V_n-2P)$.
\end{proof}

We call a solution $(P_0,D_0)$ modulo $p$ \emph{singular} if $V_n\equiv2P_0$, and \emph{nonsingular} otherwise.

\begin{proposition}\label{prop:nonsing}
If some solution on the line of $D_0$ is nonsingular, then every lift of $D_0$ to $\Z/p^k$ works.
\end{proposition}

\begin{proof}
Take any lift $D$ of $D_0$. Modulo $p$, the polynomial $G_D$ is $G_{D_0}$, and it has a simple root there. Hensel's lemma lifts this root.
\end{proof}

At a singular solution we need the shape of the curve nearby. It turns out to be very simple.

\begin{lemma}\label{lem:quadratic}
Suppose $p\mid n$. Then, modulo $p$ and ignoring terms of total degree at least $p$,
\[
F(\alpha_0+x,\beta_0+y)\equiv F(\alpha_0,\beta_0)+F_\alpha x+F_\beta y-2xy .
\]
\end{lemma}

\begin{proof}
The coefficient of $x^j$ in $(\alpha_0+x)^{n+1}$ is $\binom{n+1}{j}\alpha_0^{n+1-j}$. Since $n+1\equiv1\pmod p$, Lucas's theorem gives $\binom{n+1}{j}\equiv\binom1j=0$ for $2\le j<p$.
\end{proof}

\begin{theorem}\label{thm:morse}
Let $P_0$ be a singular solution with roots $\alpha_0,\beta_0$. Put $\delta=\alpha_0-\beta_0$ and $a=F_\alpha(\alpha_0,\beta_0)$, and let $c\equiv\delta/a\pmod p$. There is a $p$-adic number $D^\ast\equiv D_0\pmod p$ with the following property. The discriminants of the solutions modulo $p^k$ that lie above $P_0$ are exactly
\[
D^\ast+p^2c\,w^2\pmod{p^k},\qquad w\in\Z_p .
\]
In particular their number is the number of squares modulo $p^{k-2}$, which is given in closed form in \cite{Stangl}.
\end{theorem}

\begin{proof}
First, $F_Q\not\equiv0$ at $P_0$: the derivative $G'=F_P+\tfrac{P}{2}F_Q$ vanishes there, so if $F_Q$ also vanished then $F_P$ would too, against Lemma~\ref{lem:sing}. So Hensel's lemma lets us solve $F=0$ for $Q$ as a power series $Q(P)$ with integral coefficients on $P_0+p\Z_p$. Since the gradient never vanishes, every solution modulo $p^k$ comes from such a point. Put $\Delta(P)=P^2-4Q(P)$.

At a singular point the gradient of $F$ points along $(1,-1)$, so $F_\beta=-a$ with $a\neq0$. By Lemma~\ref{lem:quadratic}, near $(\alpha_0,\beta_0)$ the curve is $a(x-y)\equiv2xy$. Its tangent is the line $x=y$, and along it $P$ moves by $2x$. On the curve we get $x-y\equiv2x^2/a$. So
\[
\Delta=(\delta+x-y)^2\equiv\delta^2+\frac{4\delta}{a}x^2 .
\]
In terms of the shift $\tau=2x$ of $P$, this reads $\Delta\equiv\delta^2+c\tau^2$. So $\Delta'(P_0)\equiv0$ and $\Delta''(P_0)\equiv2c$, which is a unit. By Hensel's lemma applied to $\Delta'$, there is a unique critical point $P^\ast$ in $P_0+p\Z_p$. Put $D^\ast=\Delta(P^\ast)$. Expanding around $P^\ast$,
\[
\Delta(P^\ast+p\tau)=D^\ast+p^2\tau^2\bigl(c+p\,r(\tau)\bigr)
\]
with $r$ integral. Since $c$ is a unit, we can write $c+pr(\tau)=c\,u(\tau)^2$ with $u(\tau)\equiv1\pmod p$. The map $\tau\mapsto\tau u(\tau)$ is an isometry of $\Z_p$, hence a bijection. This proves the theorem.
\end{proof}

Singular solutions come in pairs $\{P_0,-P_0\}$. Since $n+1$ is even, $V_{n+1}(-P,Q)=V_{n+1}(P,Q)$. So the two members of a pair give the same discriminants. Two different pairs give disjoint sets when their values of $D^\ast$ differ modulo $p^2$. This does not always happen.

\begin{remark}
Take $p=61$ and $n\equiv 28487\pmod{p^2-1}$ with $p\mid n$. On the line $D_0=44$ there are six pairs of singular solutions, represented by $P_0=1,4,6,14,25,30$. The pairs for $P_0=1$ and $P_0=4$ have the same value of $D^\ast\bmod p^2$, so only five lifts of $D_0$ modulo $p^2$ work. The value of $D^\ast\bmod p^2$ depends on $n$ only through $n\bmod p(p^2-1)$. So the same coincidence occurs for $n$ divisible by $p^3$, and there the two images can overlap.
\end{remark}

When two pairs share a value of $D^\ast\bmod p^2$, their images can overlap. We do not have a closed formula for the size of the union in that case. But Theorem~\ref{thm:morse} and Proposition~\ref{prop:teich} give the union explicitly, as a finite union of translated square classes, so its size can be computed in $O(p^k)$ steps.

The centres $D^\ast$ have a closed form modulo $p^2$. In particular this says which lifts of $D_0$ work modulo $p^2$. Let $A$ and $B$ be the Teichm\"uller lifts of $\alpha_0$ and $\beta_0$ modulo $p^2$.

\begin{proposition}\label{prop:teich}
Put $p\phi=A^{n+1}+B^{n+1}-2AB$ and $\kappa=A^n-2B$. Then
\[
D^\ast\equiv(A-B)^2-2p\,(A-B)\,\phi/\kappa\pmod{p^2}.
\]
\end{proposition}

\begin{proof}
Write a lift of the solution as $\alpha=A+pa$ and $\beta=B+pb$. Since $p\mid n$, we have $(1+pu)^n\equiv1\pmod{p^2}$. So $\alpha^{n+1}\equiv A^n\alpha$, and likewise for $\beta$. Then $F=0$ modulo $p^2$ becomes $\phi+a\kappa+b(B^n-2A)\equiv0\pmod p$. At a singular point $B^n-2A\equiv-\kappa$. So $a-b\equiv-\phi/\kappa$, and $\alpha-\beta\equiv(A-B)-p\phi/\kappa$. Squaring gives the discriminant of every solution above $P_0$ modulo $p^2$. By Theorem~\ref{thm:morse}, this common value is $D^\ast\bmod p^2$.
\end{proof}

This completes Theorem~B. Let $D_0$ work modulo $p$. If some solution on its line is nonsingular, then all $p^{k-1}$ lifts work. Otherwise the lifts that work form the union of the sets in Theorem~\ref{thm:morse}, one for each pair of singular solutions. Proposition~\ref{prop:teich} gives the centres of these sets, and hence the size of the union.

We checked every formula above against a direct count for all odd composite $n<700$ and, for the prime-power results, for all singular solutions with $p\le7$ modulo $p^4$. The programs used for these checks are available from the author.

\section*{Acknowledgements}
I thank Professor Samuel Wagstaff for posing the questions of how many parameters and how many discriminants make an integer a Lucas--$V$ pseudoprime, and for his guidance and many helpful discussions during this work.

\section*{Data access statement}
No research data were generated. The results of this paper do not rest on any computation: the programs described in Section~\ref{sec:method} check formulas that are proved in full in the text. They are available from the author.

\end{document}